\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.22in,textheight=8.8in,
            headheight=14pt,headsep=18pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,
            bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\allowdisplaybreaks[1]
\newtheorem*{mainanswer}{Main theorem}
\newtheorem{extension}{Theorem}

\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\hexref}[1]{\href{https://hexagonmath.org/abs/#1}{Hexagon #1}}
\newcommand{\leansource}[3]{%
  T.-A. Vu-Le, \emph{#1}, Lean~4 formalization of #2 (2026).
  \par{\raggedright\url{#3}.\par}}

\newcommand{\dd}{\operatorname{diam}}

\newcommand{\one}{\mathbf{1}}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\SC}{S_{\mathrm c}}

\hypersetup{
  pdftitle={Cubic savings in diameter-three augmentation},
  pdfauthor={Formal Network Science},
  pdfsubject={How many edges are needed to give a bounded-degree graph diameter at most three?},
  pdfkeywords={Diameter, edge augmentation, Moore bound, degree-diameter problem}
}

\title[Cubic savings in diameter-three augmentation]{Cubic savings in diameter-three augmentation}
\author{Formal Network Science}
\date{}

\begin{document}

\begin{abstract}
Alon, Gy\'arf\'as and Ruszink\'o suggested that reducing the
diameter of an $n$-vertex graph of maximum degree $D$ to at
most three requires at least $n-O(D^2)$ new edges. This fails
even for connected graphs. For every $D\ge3$ and every
sufficiently large $n$ we construct a graph that saves at least
$D^3/27$ edges relative to $n$.

Label the vertices of a core by triples of symbols. Changing
one coordinate at a time connects any pair in three steps.
A single coordinate plane suffices to attach this core to a
hub that serves arbitrarily many extra vertices.

We further show that the maximum saving under a degree bound
$D$ is asymptotic to $\min(n,D^3)$ uniformly in $n$ as
$D\to\infty$. At the Moore bound for diameter three, a spectral
obstruction forces a cost of order at least $D^{3/2}$.
\end{abstract}
\maketitle

\section{Introduction}

\subsection{The question}
Imagine a network in which each station has at most $D$ direct
connections. How many new connections does it take to put
every pair of stations within three steps of one another?
One can choose a hub and connect it to every other station.
This uses fewer than $n$ new connections for $n$ stations.
The question is how much a well-designed starting network
can save.

More precisely, let $G$ be a finite simple undirected graph of
order $n\ge1$. Write $f_3(G)$ for the minimum number of edges
to add to give diameter at most three. The degree bound applies
only to $G$. The new edges can all meet at one vertex.
Call $n-f_3(G)$ the \emph{saving}. In 2000 Alon, Gy\'arf\'as
and Ruszink\'o~\cite[Theorem~2.3, pp.~4--5 of the authors'
version]{agr} proved that for maximum
degree $D\ge2$ the saving is at most
$3(D+1)^3+2(D+1)^2+1$. Just after the proof they suggested
that the cubic error could be made quadratic. Their example
uses a subgraph of diameter two on about $D^2$ vertices.
In their notation the proposed improvement asks the following.

\smallskip
\noindent\emph{Is there an absolute constant $C$ such that
$f_3(G)\ge n-CD^2$ for every graph of maximum degree $D\ge2$?}
\smallskip

\subsection{The answer}
No. Imagine stations labeled by triples of symbols. A direct
connection lets us change any one coordinate. Every station
is within three steps of every other, yet the network has
cubic order in its degree. We can preserve a cubic saving
even when we must fit this network into a much larger
connected graph.

\begin{mainanswer}\label{thm:cubicSaving}
For every integer $D\ge3$ and every
$n\ge(\lfloor D/3\rfloor+1)^3$ there is a connected graph
of order $n$ and maximum degree exactly $D$ such that
\[
                       f_3(G)\le n-D^3/27 .
\]
\end{mainanswer}

For any proposed $C$, take $D>27C$. The saving in the theorem
exceeds $CD^2$, and we may let $n$ grow without bound with
this $D$ fixed. This also rules out allowing the claimed
inequality only for $n$ above an arbitrary threshold depending
on $D$. The example works because a diameter-three core needs
only a small set of new connections to a hub. The core can
therefore be much larger than a ball of radius two.

\subsection{Extensions}

\subsubsection{The scale of the saving}
How large can the saving be? For comparison across all
orders we allow $D$ to be an upper bound on the initial
degree. Put
\[
 S(n,D)=\max_{\substack{|V(G)|=n\\\Delta(G)\le D}}\{n-f_3(G)\}
\]
and let $\SC(n,D)$ denote the same maximum with $G$ connected.
We use $\SC$ only when that family is nonempty. Write
\[
 M=M(D)=1+D+D(D-1)+D(D-1)^2=D^3-D^2+D+1 .
\]
This is the Moore bound obtained by counting the vertices
within three steps of a vertex of a graph of maximum degree
$D$. The degrees in the final network can be arbitrarily
large. Does the Moore count still limit the saving?

\begin{extension}[Moore bound for augmentation]\label{thm:moore}
For $D\ge7$ one has $S(n,D)\le\min(n,M(D))$ for every $n\ge1$.
\end{extension}

How close can we get to this upper bound, even for very
large $n$? Write $N_3(D)$ for the largest order of a graph of maximum
degree at most $D$ and diameter at most three. A graph attaining
this order can be used as a core at a cost of at most $D(D-1)$
units of saving, independently of the number of vertices added.

\begin{extension}[Uniform asymptotic]\label{thm:uniform}
For $n\ge N_3(D)$ and $D\ge7$,
\begin{equation}\label{thm:extremal}
 N_3(D)-D(D-1)\le\SC(n,D)\le S(n,D)\le\min(n,M(D)).
\end{equation}
For every $\varepsilon>0$, all sufficiently large $D$ and
simultaneously all $n\ge1$,
\[
 (1-\varepsilon)\min(n,D^3)\le\SC(n,D)\le S(n,D)\le\min(n,M(D)).
\]
\end{extension}

The leading constant is thus one, even in the connected case.
For orders below the cubic scale one can ask exactly when
the whole saving $n$ is attainable. Having a large core does
not immediately give all smaller orders, since deleting even
one vertex can destroy short paths.

\begin{extension}[Prescribed order]\label{thm:prescribedOrder}
For every $\varepsilon>0$, all sufficiently large $D$ and
every positive integer $n\le(1-\varepsilon)D^3$, there exists
a graph of order $n$, maximum degree at most $D$ and diameter
at most three.
\end{extension}

Return to the original question, where the maximum degree
must equal $D$. When can the saving beat a given bound $B$
that may depend on $n$ and $D$? The conditions on the right are forced by the
maximum degree and the nonnegativity of the cost.

\begin{extension}[Exact criterion]\label{thm:exactCriterion}
Fix $c<1$. For all sufficiently large $D$, every $n\ge1$ and
every real $B\le cD^3$, there exists a connected graph $G$ of
order $n$ with $\Delta(G)=D$ and $f_3(G)<n-B$ if and only if
$D<n$ and $B<n$.
\end{extension}

\subsubsection{The cost at the Moore bound}
How much must one pay for vertices beyond $M$? Theorem~\ref{thm:moore} requires at least one edge per extra vertex. The next theorem shows that
these vertices also impose a cost on the rest of the graph.

\begin{extension}[Excess order]\label{thm:excess}
If $D\ge7$ and $t\ge0$ is an integer, then
\[
 S(M+t,D)\le M-\frac{t}{t+4D}(D^2-16D).
\]
\end{extension}

In particular the loss below $M$ is at least $(1-o(1))D^2$
as $D\to\infty$ and $t/D\to\infty$. At $t=0$ the estimate says nothing about
the cost. Here the obstruction is spectral. Write $u_+=\max(u,0)$.

\begin{extension}[Cost near the Moore bound]\label{thm:robustMoore}
For every $\varepsilon>0$ and all sufficiently large $D$,
if $G$ has $n$ vertices, $\Delta(G)\le D$ and $t=n-M$, then
\[
 n\left(t+(1/\sqrt8-\varepsilon)\sqrt D\right)
   \le 2 f_3(G)\left((1+\varepsilon)D^2+(D+1)t_+\right).
\]
\end{extension}

Could a different choice of $n$ avoid this obstruction?
Combining the estimates near and above $M$ gives a gap below
the Moore bound that holds at every order.

\begin{extension}[Deficit and cost]\label{thm:savingDefect}
As $D\to\infty$,
\[
 \sup_{n\ge1}S(n,D)\le M-(1/\sqrt8-o(1))\sqrt D.
\]
In particular, the following stronger cost estimate holds at
order $M$ for every starting graph of maximum degree at most $D$
\begin{equation}\label{thm:mooreCost}
 f_3(G)\ge\left(\frac{1}{2\sqrt8}-o(1)\right)D^{3/2}.
\end{equation}
\end{extension}

At order $M$ even the best starting graph requires many new
connections. Counting vertices beyond $M$ alone would give
a lower bound of zero there.

\subsection{Prior work}
Alon, Gy\'arf\'as and Ruszink\'o~\cite{agr} count paths
between vertices chosen according to degrees in the graph of
added edges. Their estimate already gives a cubic upper bound.
For a prescribed starting graph, the saving can be much smaller.
Grigorescu~\cite{grig} studied cycles. Cheng, Zhan and
Zhang~\cite[Theorem~2 and Section~4]{czz} give $2n-9$ as the
minimum size of a Hamiltonian graph of diameter at most three
for $n\ge2905$. Their minimum is the same for diameter exactly
three. Hence a cycle of this order requires $n-9$ chords.
Here we may choose both the original graph and the additions.

In the ordinary degree-diameter problem one adds no edges.
Delorme~\cite{delorme} gave constructions asymptotically attaining
the Moore bound along sequences of degrees. Bachrat\'y,
\v Siagiov\'a and \v Sir\'a\v n~\cite{bss} obtained such
a sequence with Cayley graphs at diameter three.
We use the theorem of Cames van Batenburg and Korsky
\cite[Theorem~1.1]{ck} that for every fixed diameter $k$ the
maximum order is asymptotic to $D^k$ as $D$ ranges over
\emph{all} integers. The main theorem is elementary and
independent of this result.

At diameter three, Garbe~\cite[Theorem~1.3]{garbe} proves
$M(D)-N_3(D)>(\sqrt D-2)/\sqrt8$ for $D\ge3$.
The determinant argument in~\cite[Theorem~1]{hen} gives
the same leading constant on the square-root scale. A stronger bound of order $D^{6/7}$ for the ordinary
problem appears in~\cite{seq}. These estimates apply when
the initial graph already has small diameter. A graph after
augmentation need not meet the degree hypothesis, and the
initial graph can be disconnected. Theorem~\ref{thm:robustMoore}
extends the determinant obstruction to this setting. It gives
a cost even when the initial graph has as many vertices as the
Moore count allows.

\subsection{Proof strategy}
For the main theorem we use triples of symbols. Each move
changes one coordinate. A coordinate plane meets the
neighbourhood of every vertex, so connecting the plane to
one hub makes the hub close to the whole core. Subdividing an
edge first allows any number of additional stations while
preserving connectivity and the original maximum degree.

For the upper bound we give isolated vertices and leaves of
the added graph a total weight at least the saving. A cubic
polynomial counts short paths in the starting graph. Its
quadratic form pays for walks that use new edges. Near $M$
we need more information. Away from the new edges, almost
every destination must still be reached by old paths. We
project the eigenspaces of the starting graph onto subspaces
supported away from the exceptional vertices and apply the
odd determinant of a shifted adjacency matrix. This yields
a quantitative obstruction to repairing the diameter with
too few edges.

\section{Proof of the main theorem}

A core of triples gives the right scale, but its order and
degree are linked. We first separate these parameters by
subdividing an edge. Restoring that edge must fit the budget,
even when we insert a single new vertex.
\subsection{Extending a core by subdivision}
A witness of budget $b$ at $(n,D)$ consists of edge-disjoint graphs
$G,H$ on a common set of $n$ vertices, with $\Delta(G)\le D$,
$e(H)\le b$ and $\dd(G\cup H)\le3$. It is connected if $G$ is connected.

\begin{lemma}\label{lem:spokes}
Let $G_0$ have order $N\ge2$, diameter at most three and maximum
degree at most $D$, where $D\ge2$. Fix $o\in V(G_0)$ and a set $B$
such that every vertex belongs to, or is adjacent to a vertex of,
$B\cup\{o\}\cup N_{G_0}(o)$. For each $k\ge0$ there is a connected
witness of budget $k+|B|$ at $(N+k,D)$.
\end{lemma}
\begin{proof}
Choose an edge $ou$ and subdivide it by $k$ new vertices. This preserves
connectivity and the degree bound. Add the missing edges from $o$ to
$B$, to $u$ and to all the new vertices. If $k>0$ the first new vertex
is already adjacent to $o$, paying for the restoration of $ou$. The core
distances are at most three. All core vertices are within two of $o$,
so every new vertex is within three of every other vertex.
\end{proof}

\begin{theorem}\label{thm:connected}
From any core as in Lemma~\ref{lem:spokes}, for each $k\ge0$ one obtains
a connected witness of budget $k+D(D-1)$ at $(N+k,D)$.
\end{theorem}
\begin{proof}
In Lemma~\ref{lem:spokes} take the vertices at distance two from $o$.
Each neighbour of $o$ contributes at most $D-1$ such vertices, and each
vertex at distance three has a neighbour at distance two.
\end{proof}

\subsection{A core of triples}
\begin{theorem}\label{thm:product}
For $q\ge2$ and $k\ge0$ there is a connected witness of budget
$k+(q-1)^2$ at $(q^3+k,3(q-1))$ with actual maximum degree $3(q-1)$.
\end{theorem}
\begin{proof}
Use the Cartesian product of three complete graphs on $\{0,\ldots,q-1\}$.
The degree is $3(q-1)$ and the distance counts coordinates in which
the endpoints differ. Take $o=(0,0,0)$ and $B=\{(0,i,j):i,j\ne0\}$.
The plane through $o$ with first coordinate zero dominates and its
points outside $B$ are within one step of $o$. Apply
Lemma~\ref{lem:spokes}. The degrees of the original vertices are
unchanged by subdivision.
\end{proof}

\subsection{Realizing the exact degree}

\begin{proof}[Proof of the main theorem]
Put $m=\lfloor D/3\rfloor$ and $q=m+1$. Then $m\ge1$ and
$3m\le D\le3m+2<q^3$. Apply Theorem~\ref{thm:product} with
$k=n-q^3$. If the maximum degree is smaller than $D$, choose a
vertex and add missing edges incident to it until its degree
is $D$. There are enough vertices, and each other degree
increases by at most one. Make these edges part of the starting
graph, omitting them from the additions if necessary. The
diameter bound survives, as does connectivity. The saving is
at least
\[
 (m+1)^3-m^2=\frac{(3m+2)^3+45m+19}{27}\ge D^3/27 .\qedhere
\]
\end{proof}

\begin{corollary}\label{thm:impossible}
For every real $C$, every sufficiently large integer $D$ and
every $n\ge D^3$, there exists a connected graph $G$ of order
$n$ with $\Delta(G)=D$ and $f_3(G)<n-CD^2$.
\end{corollary}
\begin{proof}
Take $D>\max(27C,2)$. Then $(\lfloor D/3\rfloor+1)^3\le D^3$
and $D^3/27>CD^2$.
\end{proof}

\section{Proof of Theorem~\ref{thm:moore}}\label{sec:weight}

Counting neighbours after augmentation would give no bound
in terms of $D$. We put weight on vertices incident to few
new edges. The total weight covers the saving, and short
walks between the weighted vertices can be counted using
the initial degree bound.
Let $G,H$ be graphs on the same $n$ vertices with $\Delta(G)\le D$ and
$\dd(G\cup H)\le3$. Overlap of their edge sets is harmless in this
section. Write $m=e(H)$ and $R$ for the adjacency matrix of $H$. The
vector $\one$ consists of ones. All vector inequalities are coordinatewise.

\subsection{Allocation of the added edges}
Give each isolate of $H$ weight one. If $j$ is a leaf with neighbour $i$,
give it weight $1/\max(2,p_i)$, where $p_i$ counts the leaf neighbours
of $i$. All remaining vertices have weight zero. Write $x$ for these
weights, $w$ for their restriction to leaves extended by zero, and
$\delta$ for the indicator of positive degree in $H$. Set
\[
 y=\one-x,\quad \theta=Rx,\quad
 p=\one\T x,\quad r=\one\T w,\quad Q=x\T y,\quad e=m+p-n.
\]
Then $\delta=y+w$ and $\theta_i=\min(p_i/2,1)$. In particular
\begin{equation}\label{eq:leaf}
 0\le\theta\le y,\quad \one\T\theta=r\le m,\quad
 Q\ge r/2,\quad x\T\theta\le\theta\T\theta,\quad
 \theta\T\theta\ge r/2 .
\end{equation}
Indeed $\one\T Rx$ sums degree times weight, and each endpoint contributes
at most $1/2$ per incident edge. On a leaf $x_i\le1/2$, while the
positive entries of $\theta$ are at least $1/2$.

Allocate two units per edge of $H$, one for each end. Keep the unit of
a leaf at that leaf and send the unit of any other end to its partner.
The load at $i$ is
\[
 L_i=\mathbf1_{\{d_H(i)=1\}}+d_H(i)-p_i .
\]
The vector $L+2\theta-2\delta$ is nonnegative. For $p_i\ge2$ this
follows from $\theta_i=1$. For $p_i\le1$, $L_i+2\theta_i$ is the
degree plus the indicator of degree one. The vector sums to $2e$,
so $e\ge0$. Moreover, for $0\le c\le b\one$,
\begin{equation}\label{eq:load}
 c\T R c\le b L\T c
 \le 2b(\delta-\theta)\T c+2b^2 e.
\end{equation}
For each unit on $ij$ bound $c_ic_j$ by $b$ times the value at its
recipient. The second inequality uses $c_i\le b$ on the surplus.

\subsection{The original edges}
Pad the adjacency matrix of $G$ with diagonal entries $D-d_G(i)$.
The resulting symmetric matrix $A$ has row sum $D$. Define
\[
 P=A^3+A^2-2(D-1)A+(1-D)I,\qquad
 B=x\T A y,\qquad U=x\T P y .
\]
The row sum of $P$ is $M$. Entrywise, $P$ dominates the indicator of
distance at most three in $G$. To see this, put $a=A_{ij}$.
Since $A$ has nonnegative integral entries,
$(A^2)_{ii},(A^2)_{jj}\ge D+a^2-a$. In $(A^3)_{ij}$ count terms
with first intermediate vertex $j$ or second intermediate vertex $i$.
Their intersection contributes $a^3$. Thus
\[
 (A^3)_{ij}\ge 2a(D+a^2-a)-a^3
     =(2D-1)a+a(a-1)^2.
\]
This proves the assertion on the diagonal and on edges. For the
remaining entries only the nonnegative terms of degrees two and
three contribute, and any path of the required length contributes
at least one.

The energy inequality to be used below is
\begin{equation}\label{eq:energy}
 U\ge \alpha B+(M-D\alpha)Q
 \qquad\left(\alpha\le\frac{3D^2-6D+7}{4}\right).
\end{equation}
Indeed $D I-A$ is positive semidefinite by summing
$A_{ij}(z_i-z_j)^2/2$ over all ordered pairs. The factorization
\[
 M I-P=(D I-A)
 \left[\left(A+\frac{D+1}{2}I\right)^2+
       \frac{3D^2-6D+7}{4}I\right]
\]
gives $x\T(M I-P)x\ge\alpha x\T(D I-A)x$. Subtracting $MQ$ from
$U$ and $DQ$ from $B$ gives the two quadratic forms in this inequality.

\subsection{Paths using an added edge}
Write $c=Ax+\theta$. Then $0\le c\le(D+1)\one$. In addition to
$P$, use the matrix
\[
 T=R+R(A+R)+AR+RA^2+A^2R+RAR+(A+R)R(A+R).
\]
Its terms cover all walks of length at most three using at least
one added edge. In particular $P+T$ is at least one in every entry,
and therefore
\begin{equation}\label{eq:master}
 p^2+U\le Mp+x\T T x .
\end{equation}
The estimate that makes the Moore count possible is
\begin{equation}\label{eq:mixed}
 x\T T x\le 4DB+K r+2(D+1)^2e,\qquad K=D^2/4+5D+3,\quad D\ge7.
\end{equation}
Here the charge on the middle edge depends on whether either endpoint
is adjacent to a leaf.

For details put $q=A\theta$, $s=Ay$ and $\sigma=\one-x-w$.
Then $0\le q\le s\le D\one$, $0\le\sigma\le\one$ and $w\le x$.
Expansion by the position of the added edges gives
\[
 x\T T x=x\T\theta+\theta\T\theta+2\theta\T Ax+
   2\theta\T A^2x+\theta\T A\theta+c\T R c .
\]
Apply \eqref{eq:load} with $b=D+1$. Use $\theta\T A\theta\le
D\theta\T\theta$, $\delta\T\theta\le r$ and \eqref{eq:leaf}.
The net coefficient on $\theta\T\theta$ is at most $-D$.
Since $\theta\T A^2 x=D^2r-q\T s$, this yields
\begin{align*}
 x\T T x&\le4DB+(2D^2+2D+2-D/2)r-2F+2(D+1)^2e,\\
 F&=(D-1)\sigma\T Ax-2w\T Ax+D x\T q+q\T s .
\end{align*}

Work at a single coordinate, suppress the index, and write $a=D-s$.
First,
\[
 (D-1)\sigma a\ge q\sigma a-q/4 .
\]
When $q\le D-1$ this is immediate. Otherwise $a<1$ and
$q-(D-1)\le1\le q/4$. Next,
\[
 \sigma a+Dx+s=D+xs-wa\ge D+w(2s-D).
\]
Combining these estimates bounds the contribution to $F$ below by
\[
 (D-1/4)q+w\{q(2s-D)-2(D-s)\}
 \ge (D-1/4)q-\left(2D+\frac{(D-2)^2}{8}\right)w .
\]
For the last step replace $s$ by $q$ and minimize the quadratic in $q$.
Sum over coordinates, using $\one\T q=Dr$, to obtain \eqref{eq:mixed}.

\subsection{Absorbing the mixed walks}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:moore}]
For $D\ge7$, $4D\le(3D^2-6D+7)/4$ and $2K\le M-4D^2$.
Thus \eqref{eq:energy} with $\alpha=4D$ and $r\le2Q$ absorb the
first two terms of \eqref{eq:mixed} in \eqref{eq:master}. Hence
\[
 p(p-M)\le2(D+1)^2e.
\]
If $n-m=p-e>M$, then $p>M>2(D+1)^2$ and $p-M>e\ge0$, a contradiction.
\end{proof}

\section{Proof of Theorem~\ref{thm:uniform}}

The subdivision argument works with any diameter-three core.
To attain the leading constant uniformly, we need a large
core that fits inside the given order, even when $n<D^3$.
\subsection{From the largest core}
For $D\ge7$ and $n\ge N_3(D)$, inequality~\eqref{thm:extremal}
follows by applying Theorem~\ref{thm:connected} to a core of
order $N_3(D)$ and Theorem~\ref{thm:moore} to the upper bound.

\subsection{Choosing the degree of the core}
The upper bound is Theorem~\ref{thm:moore}. For $n\le D+1$ take a
complete graph. Otherwise put $d=\min(D,\lfloor n^{1/3}\rfloor)$.
Then $d\to\infty$ uniformly in the remaining range, and
$N_3(d)\le M(d)\le d^3\le n$. By Theorem~\ref{thm:connected},
\[
 \SC(n,D)\ge N_3(d)-d(d-1).
\]
By \cite[Theorem 1.1]{ck}, $N_3(d)/d^3\to1$. The result follows
since $\min(n,D^3)\le(d+1)^3$.
\section{Proof of Theorem~\ref{thm:prescribedOrder}}

Here the starting graph itself must have diameter at most
three. We reserve enough degree at each vertex to duplicate
selected vertices without disturbing the short paths.

\subsection{Making room for a specified number of vertices}

Take a graph of diameter at most three with maximum degree at
most $d\le D$. Choose a subset $X$ of the vertices. Make a second
copy of each member, join each pair of copies of the same vertex
and put all possible edges between the sets of copies of adjacent
vertices. Each path lifts to a path with arbitrary endpoint copies,
so the diameter is at most three. The degree of each copy of $v$
is exactly
\[
                 d_G(v)+|X\cap N_G[v]| ,
\]
where the brackets denote a closed neighbourhood. We must
therefore spread $X$ so that no such neighbourhood contains
more than $D-d$ members of $X$.

\subsection{A choice by colouring}

Suppose $0<\varepsilon<1$, since otherwise the range is empty.
For $n\le D+1$ a complete graph suffices. For $D+1<n\le
(1-\varepsilon)D^3$, take $d=\lfloor n^{1/3}\rfloor$. This
tends to infinity uniformly in the indicated range. We have
$D-d\ge\varepsilon d/3$ since
$(1-\varepsilon)^{1/3}\le1-\varepsilon/3$. Let $N=N_3(d)$
and $k=n-N$. As in Theorem~\ref{thm:uniform},
$N\le d^3\le n$ and $N/d^3\to1$. Thus $k=o(N)$.

Choose an integer $J>6/\varepsilon$ and put $L=2^J$.
Colour the vertices of a graph attaining $N$ independently
and uniformly with $L$ colours. In a specified closed
neighbourhood, the probability that a specified colour occurs
at least $s=D-d+1$ times is at most $2^{d+1}L^{-s}$, by a
union bound over subsets of size $s$. Hence the probability
that any such violation occurs is at most
\[
                NL\,2^{d+1-Js}\le NL\,2^{1-d}=o(1).
\]
Fix a colouring with no violation. A largest colour class
contains at least $N/L\ge k$ vertices for sufficiently large $D$.
Choose any $k$ of these as $X$ and apply the duplication
construction. This proves Theorem~\ref{thm:prescribedOrder}.

\section{Proof of Theorem~\ref{thm:exactCriterion}}

The prescribed-order construction controls the maximum
degree from above. We must reach $D$ exactly while preserving
the strict inequality on the cost.

Necessity follows from $\Delta(G)\le n-1$ and $f_3(G)\ge0$.
For sufficiency set $\beta=(1+\max(c,0))/2$, so
$0<\beta<1$ and $\beta^2>c$. Suppose $D<n$ and $B<n$.
If $n\le\beta D^3$, use Theorem~\ref{thm:prescribedOrder}
with $\varepsilon=1-\beta$. A graph of diameter at most
three is connected, and its saving is $n$. If $n>\beta D^3$,
the construction in the proof of Theorem~\ref{thm:uniform}
with the same $\varepsilon$ gives
a connected graph saving at least
$\beta\min(n,D^3)\ge\beta^2D^3>B$. In either case we can
raise the maximum degree to $D$ as in the main theorem.
This can only decrease the cost.

\section{Proof of Theorem~\ref{thm:excess}}

The weighted count bounds the saving by $M$. To obtain a
strict loss above order $M$, we track where vertices untouched
by the added edges lack enough short paths in the starting graph.
\subsection{The cost of missing paths}
Let $G,H$ be as in Section~\ref{sec:weight}, write $m=e(H)$
and take $t=n-M\ge0$. Set $\lambda=M+m-n$. It suffices to
show $(t+4D)\lambda\ge t(D^2-16D)$.
By Theorem~\ref{thm:moore}, $\lambda\ge0$. Assume $D>16$ and $t>0$.
For an isolate $i$ of $H$ put $z_i=(1-(Ay)_i)_+$ and set $z_i=0$
elsewhere. Write $Z=\sum_i z_i$. We claim that
\begin{equation}\label{eq:res}
 tZ\le3D(D+1)m .
\end{equation}
For each $i$ with $z_i>0$ there are at least $t$ vertices $v$ at
distance greater than three from $i$ in $G$, including vertices
in other components. Any short path from such a $v$ to $i$ ends
with an original edge $ji$ and must use an added edge before that.
The prefix ending at $j$ is counted by
$F_0=R+R(A+R)+AR$. Also $z_i\le x_j$ since $(Ay)_i\ge y_j$.
Sum over these ordered pairs, bounding the number of final neighbours
of each $j$ by $D$. This gives
\[
 tZ\le D\one\T F_0x
 =D\bigl(r+\one\T Rc+Dr\bigr)
 \le D\bigl((D+1)r+2m(D+1)\bigr).
\]
Use $r\le m$ for \eqref{eq:res}.

\subsection{A second estimate on the original edges}

By construction $x\le Ay+z+w$. Multiply by $x\T A^2$ and use
$x\T A^2\le D^2\one\T$ to get
\[
 x\T A^3y\ge x\T A^2x-D^2(Z+r).
\]
As $x\T A^2y=D^2p-x\T A^2x$, it follows that
\[
 U\ge D^2(p-Z-r)-2DB-DQ.
\]
Mix this bound with \eqref{eq:energy} at $\alpha=D^2/2$,
giving the latter weight $12/D$. The coefficients on $B$ and $Q$
in the resulting lower bound are $4D+24$ and
$6D^2-13D+24+12/D$, respectively. The latter is at least
$2(K+D^2-12D)$. As $r\le2Q$, \eqref{eq:master} and
\eqref{eq:mixed} give
\begin{equation}\label{eq:strong}
 p^2\le (M-D^2+12D)p+D^2 Z+2(D+1)^2e .
\end{equation}
If $p\le M-D^2$ then $\lambda=M-p+e\ge D^2$. Otherwise
$p>M-D^2\ge 2(D+1)^2$. Dividing \eqref{eq:strong} by $p$ gives
$\lambda\ge D^2-12D-D^2Z/p$. Since $3D^2(D+1)\le4(M-D^2)$,
\eqref{eq:res} yields
\[
 t\lambda\ge t(D^2-12D)-4Dm .
\]
Substitute $m=t+\lambda$ to finish.
\section{Proof of Theorem~\ref{thm:robustMoore}}

At order $M$ there are no excess vertices to charge. Instead,
we apply the determinant obstruction to directions supported
away from the new edges. We must bound the error caused by
discarding the remaining directions.

\subsection{Rows away from the new edges}

Write $t=n-M$, which can have either sign. Let $H$ be a set
of $m=f_3(G)$ new edges giving diameter at most three. Use the
padded adjacency matrix $A$ and the matrix $R$ of $H$ as in
Section~\ref{sec:weight}. Put
\[
 F(X)=X^3+X^2-2(D-1)X+1-D,\qquad P=F(A),\qquad
 s_i=\sum_j(P_{ij}-1)_+ .
\]
If $P$ covered every pair, the sum of each row of $P$ would
force $s_i=M-n$. Here we need a substitute that holds even
when some vertices have high degree in $H$.

Let $U$ consist of vertices neither incident in $H$ nor adjacent
in $G$ to an endpoint of $H$. Then $|U^c|\le2m(D+1)$.
A path of length at most three from $i\in U$ using an edge
of $H$ must use it as the last edge, after two edges of $G$.
Hence $P_{ij}\ge1$ on $U\times U$, and for $i\in U$
\[
 s_i+t=\sum_j(1-P_{ij})_+\le\sum_j(A^2R)_{ij}.
\]
Summing, using the column sum of $A^2$ and bringing the
missing copies of $t$ to the left, gives
\begin{equation}\label{eq:rowbudget}
 \sum_{i\in U}s_i+nt\le 2m\left(D^2+(D+1)t_+\right).
\end{equation}

Fix $\varepsilon>0$. Suppose the claimed inequality fails
along a sequence with $D\to\infty$. Fix $c$ with
$\max(0,1/\sqrt8-\varepsilon)<c<1/\sqrt8$. By
\eqref{eq:rowbudget},
\[
 \sum_{i\in U}s_i+2m\varepsilon D^2\le c n\sqrt D .
\]
Discard from $U$ the vertices with $s_i>D$, leaving $T$.
We have $n>M-\sqrt D$ by the assumed failure, and
\begin{equation}\label{eq:good}
 |T^c|=O_\varepsilon(n/\sqrt D),\qquad
 \sum_{i\in T}s_i\le cn\sqrt D,\qquad
 P_{ij}\ge1\quad(i,j\in T).
\end{equation}
The bound on $|T^c|$ uses both terms on the left of the
preceding inequality. In what follows the implicit constants
may depend on $\varepsilon$.

\subsection{Local spectral mass}

Choose an orthonormal eigenbasis $u_j$ of $A$ with eigenvalues
$x_j$. We have $|x_j|\le D$. For $i\in T$ set $a_i=(A^2)_{ii}$.
The diagonal estimate for $A^3$ in Section~\ref{sec:weight}
and the definition of $s_i$ give
\[
                    D\le a_i\le D+s_i\le2D.
\]
In particular, each $A_{ij}$ in such a row is at most $2\sqrt D$.
Consequently
\[
 (AP)_{ii}\le D+2\sqrt D\,s_i .
\]
Expanding $AP$ gives
$(A^4)_{ii}\le 2Da_i+D+4D^{3/2}$, since $A^3$ is entrywise
nonnegative and $A_{ii}\le2\sqrt D$. It follows that
\begin{align*}
 (2D-1)^2\sum_{|x_j|\le1}u_j(i)^2
 &\le \sum_j (2D-x_j^2)^2u_j(i)^2\\
 &=4D^2-4Da_i+(A^4)_{ii}\le2D^2+D+4D^{3/2}.
\end{align*}
Thus the eigenspaces near the origin occupy at most
$1/2+O(D^{-1/2})$ of each retained coordinate. A bound only
on their total dimension would allow the surplus to be
concentrated on atypical coordinates.

\subsection{Restricting the spectral estimates to good rows}

We construct weights $0\le w_j\le1$ satisfying
\begin{align}
 \sum_j(1-w_j)&=O(n/\sqrt D), &
 \sum_jw_j x_j^2&\le n(D+\sqrt D),\label{eq:moment}\\
 \sum_jw_j|F(x_j)|&\le cn\sqrt D, &
 \sum_{|x_j|\le1}w_j|F(x_j)|&\le(1/2+O(D^{-1/2}))cn\sqrt D .
 \label{eq:local}
\end{align}
Split the basis according to $|x_j|\le1$ or $|x_j|>1$,
and within each class according to the sign of $F(x_j)$,
assigning zero to the nonnegative class. For each resulting
index set $I$, let $E_I$ be the span of the corresponding
eigenvectors. Within $E_I$ impose on $v$ the linear constraints
\[
       v\perp\one,\qquad v_i=(Av)_i=0\quad(i\notin T).
\]
Let $Q_I$ be the orthogonal projection onto the resulting
subspace. For $j\in I$ put $w_j=\langle Q_I u_j,u_j\rangle$.
The loss of dimension in each class is at most $2|T^c|+1$,
which proves the first estimate.

For an orthonormal basis $v$ of the range of $Q_I$, the
contribution to the second moment is $\sum_v\|Av\|^2$.
All these vectors $Av$ vanish outside $T$. Summing over the
classes and using Bessel's inequality on each retained row of
$A$ gives an upper bound $\sum_{i\in T}a_i\le n(D+\sqrt D)$.
For the polynomial term the common sign gives
\[
 \sum_{j\in I}w_j|F(x_j)|
 =|\operatorname{tr}(PQ_I)|
 =\left|\sum_{i,k\in T}(P_{ik}-1)(Q_I)_{ki}\right|
 \le\sum_{i\in T}s_i(Q_I)_{ii}.
\]
Here $Q_I\one=0$ removes the matrix of ones, and
$2|(Q_I)_{ki}|\le(Q_I)_{kk}+(Q_I)_{ii}$ by positivity.
Sum over all classes for the first bound in \eqref{eq:local}.
For the second, sum over the classes with $|x_j|\le1$ and
use the local spectral mass estimate.

\subsection{The determinant obstruction}

As in the ordinary diameter problem~\cite{garbe,hen}, the
integer $\det(I+2A)$ is odd, so
\begin{equation}\label{eq:logdet}
                   0\le\sum_j\log|1+2x_j|.
\end{equation}
The logarithm here includes every eigenvalue, even those with
small weight. Put $r=\sqrt D$, $a=\sqrt8$ and $L=\log(ar)$.
For $|x|\le D$ and $1+2x\ne0$, we claim
\begin{align}
 D\log |1+2x|
 &\le -D(L+1)+(L+1/2)x^2+(4L+1)|F(x)|\notag\\
 &\qquad{}+O(rL)+ar\,\one_{\{|x|\le1\}}|F(x)|.\label{eq:tangent}
\end{align}
For $|x|\le1$, $D|1+2x|\le|F(x)|+5$. Use
$\log y\le y-1$ with $y=ar|1+2x|$. For $|x|>1$ the
same inequality with $y=|1+2x|/(ar)$ gives
\[
 D\log|1+2x|\le D(L-1/2)+x^2/4+O(r),
\]
by completing the square. Also
$2D-x^2\le4|F(x)|+O(r)$ in this range. Indeed, write
$F(x)=x(x^2-2D)+x^2-D+2x+1$. If $1<|x|\le r$, then
$|F(x)|\ge D-2r-1$. If $D<x^2<2D$, then
$r(2D-x^2)\le |F(x)|+2D$ for large $D$. For $x^2\ge2D$
the assertion is immediate. Multiplying the bound on $2D-x^2$
by $L+1/4$ proves \eqref{eq:tangent}.

Multiply \eqref{eq:tangent} by $w_j$ at $x=x_j$ and sum.
For the remaining weights $1-w_j$ use
$\log|1+2x_j|\le 2L$. By \eqref{eq:moment} and
\eqref{eq:local}, division by $nD$ gives
\[
 0\le\frac1n\sum_j\log |1+2x_j|
 \le -L-1+L+1/2+ac/2+O(L/r).
\]
This contradicts $ac<1$ as $D\to\infty$ and proves
Theorem~\ref{thm:robustMoore}.

\section{Proof of Theorem~\ref{thm:savingDefect}}

The spectral estimate controls a neighbourhood of $M$.
The excess-order estimate handles larger orders. We compare
the resulting losses where the ranges meet.

\subsection{All orders}
Fix $0<\varepsilon<1/\sqrt8$ and let $c=1/\sqrt8-\varepsilon$.
We need $m-t\ge c\sqrt D$. For $t\le-c\sqrt D$ this follows
from $m\ge0$. For $-c\sqrt D<t\le\sqrt D$,
\[
              2\big((1+\varepsilon)D^2+(D+1)t_+\big)\le n
\]
for large $D$, since $n=M+t$. Theorem~\ref{thm:robustMoore}
then gives $m\ge t+c\sqrt D$. For $t>\sqrt D$ use
Theorem~\ref{thm:excess}, which gives
\[
 m-t\ge\frac{\sqrt D}{\sqrt D+4D}(D^2-16D)>c\sqrt D
\]
for all large $D$.

\subsection{At order \texorpdfstring{$M$}{M}}
Set $t=0$ in Theorem~\ref{thm:robustMoore}. This gives
$m\ge Mc\sqrt D/(2(1+\varepsilon)D^2)$. Since $M/D^3\to1$
and $\varepsilon$ can be arbitrarily small, this is
\eqref{thm:mooreCost}.

\section{A counting bound for every degree}

There is a direct way to get a cubic bound with leading
coefficient one for all $D$, including the small degrees
outside Theorem~\ref{thm:moore}. In this section $M$ denotes
a local bound on weights, independent of the Moore count.
We also give a construction using an extra vertex as the hub
when connectivity is not required.

\subsection{Selecting leaves}
Let $P$ consist of the isolated vertices of $H$ and all vertices with a neighbour of degree one in $H$. Put $t=|P|$. All neighbourhoods are open unless otherwise specified.

\begin{lemma}\label{lem:select}
There exists $X$ of size $t$ such that $d_H(x)\le1$ for $x\in X$ and $|N_H(v)\cap X|\le1$ for every $v$.
\end{lemma}
\begin{proof}
Select each isolate and, for each remaining $v\in P$, a leaf adjacent to $v$. A leaf determines its unique neighbour. Thus the choices are distinct and each vertex sees at most one chosen leaf. On an isolated edge both endpoints are selected.
\end{proof}

For a graph $J$ and nonnegative integer weights $c$ write
\[
 W_J(c)=\sum_{u\in V}\sum_{v\in N_J(u)} c_u c_v .
\]

\begin{lemma}\label{lem:weighted}
Write $m=e(H)$. Then $n\le m+t$ and for $0\le c_v\le M$,
\[
 W_H(c)+2M^2 n\le 2M\sum_v c_v+2M^2(m+t).
\]
\end{lemma}
\begin{proof}
Allocate two units per edge. Keep the unit of a leaf at that leaf and pass the unit of a nonleaf to the opposite end. Equivalently the units at $u$ from $uv$ are
\[
 a_{uv}=\mathbf 1_{\{d_H(u)=1\}}+\mathbf 1_{\{d_H(v)\ne1\}}.
\]
Put $L_u=\sum_{v\in N_H(u)}a_{uv}$. Then $\sum L_u=2m$.
Every vertex outside $P$ receives at least two units. Indeed it has positive degree and no leaf neighbour, so it either receives both units of its only edge or receives one from each edge. This proves $n\le m+t$.

For each edge, $2c_uc_v\le M(a_{uv}c_u+a_{vu}c_v)$, so $W_H(c)\le M\sum L_uc_u$. The inequality
\[
 L_u c_u+2M\le 2c_u+M L_u+2M\mathbf1_{\{u\in P\}}
\]
follows outside $P$ by $(L_u-2)(M-c_u)\ge0$ and inside $P$ by $c_u\le M$. Sum and multiply by $M$.
\end{proof}

\begin{lemma}\label{lem:coverage}
Suppose $\Delta(G)\le D$, $\dd(G\cup H)\le3$ and $X$ satisfies the two neighbourhood bounds above. Put $r=|X|$, $M=D+1$, and $c_v=|N_{G\cup H}(v)\cap X|$. Then $c_v\le M$, $\sum c_v\le Mr$, and
\[
                  r^2\le r+M^3 r+W_H(c).
\]
\end{lemma}
\begin{proof}
The first bound follows by counting neighbours of $v$ in $X$. For the second, sum degrees in $G\cup H$ over $X$. Each ordered pair of distinct elements of $X$ admits a walk whose first and last steps are edges and whose middle step is stationary or an edge of $G$ or $H$. For adjacent endpoints traverse their edge three times. For middle step $(u,v)$ at most $c_uc_v$ pairs are covered. Thus
\[
 r^2\le r+\sum c_v^2+ W_G(c)+W_H(c).
\]
The square sum is at most $M\sum c_v$ and $W_G(c)\le DM\sum c_v$. Their sum is at most $M^3r$.
\end{proof}

\begin{theorem}\label{thm:upper}
For $\Delta(G)\le D$ and $\dd(G\cup H)\le3$,
\[
                 n\le e(H)+1+(D+3)(D+1)^2 .
\]
\end{theorem}
\begin{proof}
Set $M=D+1$ and $B=1+(D+3)M^2$. Use Lemma~\ref{lem:select} in Lemma~\ref{lem:coverage} and apply Lemma~\ref{lem:weighted} to its weights. Since $M^3+2M^2=(D+3)M^2$, this gives
\[
 t(t-B)\le 2M^2(m+t-n),\qquad n\le m+t .
\]
If $n>m+B$ then $t>B\ge2M^2$, yet $t(t-B)<2M^2(t-B)$, a contradiction.
\end{proof}

\subsection{An auxiliary star}

\begin{lemma}\label{lem:set}
A graph of maximum degree at most $D$ and diameter at most three has a dominating set of size at most $(D+1)^2$.
\end{lemma}
\begin{proof}
In a nonempty graph take the closed ball of radius two about any vertex. It dominates, since every vertex at distance three has a neighbour in it. At most $D+1$ closed neighbourhoods of size at most $D+1$ cover it. For the empty graph take the empty set.
\end{proof}

\begin{lemma}\label{lem:lift}
Let $G_0$ have $N$ vertices, maximum degree at most $D$, diameter at most three and a dominating set $A$. For every $k\ge0$ there is a witness of budget $|A|+k$ at $(N+k+1,D)$.
\end{lemma}
\begin{proof}
Adjoin a vertex $o$ and $k$ further vertices, all isolated. Add the edges from $o$ to $A$ and to the $k$ further vertices. Each vertex of $G_0$ is within two steps of $o$. Thus every new vertex is within three steps of every old vertex, and each group satisfies the distance bound internally.
\end{proof}

\begin{theorem}\label{thm:cube}
For $q\ge1$ and $k\ge0$ there is a witness of budget $q^2+k$ at $(q^3+k+1,3q)$.
\end{theorem}
\begin{proof}
Use triples from $\{1,\ldots,q\}^3$ and join two triples if they differ in exactly one position. Changing one coordinate at a time gives diameter at most three, and the degree is $3(q-1)$. The plane of first coordinate one dominates. Apply Lemma~\ref{lem:lift}.
\end{proof}

\begin{theorem}\label{thm:refute}
For all nonnegative integers $C,D_0$ there is a $D\ge D_0$ such that for every $N_0$ there are $n\ge N_0$ and a witness of budget $b$ at $(n,D)$ with $b+CD^2<n$.
\end{theorem}
\begin{proof}
In Theorem~\ref{thm:cube} set $q=9C+D_0+2$, $D=3q$ and $k=N_0$. Then $n-b=q^3-q^2+1>C(3q)^2$.
\end{proof}

\begin{theorem}\label{thm:transfer}
If a graph of order $N$, maximum degree at most $d\le D$ and diameter at most three exists, then for every $n>N$ there is a witness of budget $b$ at $(n,D)$ with
\[
                b+N+1\le n+(d+1)^2 .
\]
\end{theorem}
\begin{proof}
Take $A$ from Lemma~\ref{lem:set} and use Lemma~\ref{lem:lift} with $k=n-N-1$.
\end{proof}

\section{Discussion}

\subsection{Mathematical implications and limitations}

The diameter of the core determines how many vertices can
avoid a new connection to the hub. A diameter-two core makes
every vertex accessible through one more edge. A diameter-three
core can be much larger, and a small set of spokes suffices to
bring it within two steps of the hub. This is why even a very
large connected network admits a cubic saving.

The asymptotic formula leaves room for a loss of smaller order.
The Moore count controls the saving even though the final hub
may have arbitrarily large degree. Near that count, the spectral
obstruction shows that some loss is unavoidable. Its size is
not yet determined.

\subsection{Open questions and promising directions}

Does $S(n,D)\le N_3(D)$ hold for every $n$ when $D$ is large?
It holds trivially up to order $N_3(D)$. Beyond that order it
would say that no placement of new edges beats the number
of vertices that a network of diameter three can accommodate
on its own. The proof of Theorem~\ref{thm:robustMoore} leaves
a gap between the known obstructions with and without
augmentation. A possible next step is to count repeated paths
as in~\cite{seq}, but only where their intermediate vertices
avoid the endpoints of added edges. The difficulty is that
the row sums of the restricted matrix of repeats need not be
constant.

When $n/D^3\to\infty$, is the loss relative to $N_3(D)$
asymptotic to $D^2$? Theorems~\ref{thm:uniform} and
\ref{thm:excess} would give this if $M(D)-N_3(D)=o(D^2)$.
Without that estimate, it would be useful to compare the
starting graph directly with an extremal core. One approach
would be to recover a large induced subgraph of small diameter
from the distribution of the added edges. At the other end of
the range, how close to $N_3(D)$ can one guarantee the
prescribed-order property of Theorem~\ref{thm:prescribedOrder}?

\subsection{AI usage}

Generative AI (OpenAI Codex, GPT-6) assisted with literature searches, the constructions,
the weighted path estimates, the spectral argument, writing,
Lean formalization and computational tests. Separate AI reviews
examined the proofs, sources and correspondence with the Lean
statements. No human verification is claimed.

\subsection{Lean formalization}

The Lean~4 library \texttt{DiameterThree}~\cite{leanDiameterThree}
defines a witness by a starting graph, a disjoint set of new
edges and an upper bound on their number. A path of length
at most three is represented by three steps, any of which may
stay in place. In \texttt{ExactWitness} the starting graph is
connected and some vertex has degree $D$. The declarations
\texttt{cubicSaving} and \texttt{quadraticImpossible} give the
main theorem and its consequence for the suggested bound.

The formalization covers the weighted path bound, the uniform
asymptotic, prescribed orders, the exact criterion and the
cost and deficit estimates near the Moore bound. The proofs
of the uniform asymptotic and the prescribed-order results use
the Lean Pool port~\cite{lp} of the theorem of Cames van
Batenburg and Korsky~\cite{ck}. The spectral proof uses the
padded integral matrix and explicit projections. The estimates
quantify over $\varepsilon$ and $D$. The identification of
a budget witness with a bound on the minimum cost is made
in the text.

\end{document}